\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Triple degeneracy and Frobenius descent for a strict chain of polynomial centres},pdfauthor={Pengcheng Chen}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\one}{\mathbf 1}
\newcommand{\LL}{\mathcal L}
\newcommand{\UU}{\mathcal U}
\newcommand{\EE}{\mathbb E}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\kk}{K(T)}
\DeclareMathOperator{\lc}{lc}
\allowdisplaybreaks[1]
\title{Triple degeneracy and Frobenius descent\\
for a strict chain of polynomial centres}
\author{Pengcheng Chen}
\date{30 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We classify the polynomial solutions of a split Thue equation of degree
$d\ge7$ over an algebraically closed field of arbitrary positive
characteristic. The polynomial centres have strictly increasing
degrees after the zero centre. A product of differential determinants
over the nondegenerate triples gives a degree bound even when some
determinants vanish. When the characteristic divides the degree,
ordinary Frobenius descent can fail. We first remove a common scale
and then fix three centres on the projective line. At the maximal
common Frobenius level, the degree bound excludes nondegeneracy
and the differential equation for complete degeneracy forces a
further descent. No coprimality of the centres is required.
\end{abstract}

\section{The equation}

Let $K$ be algebraically closed of prime characteristic $p$ and
$d=n+1\ge7$. All centre indices run from $0$ to $n$. Take $x_0=0$ and
$x_i\in K[T]$ of degrees $0<h_1<\dots<h_n$ for $1\le i\le n$.
Write $h_0=0$ as an indexing convention. Put
\[
 P(z)=\prod_i(z-x_i),\quad f(z)=P(z)+1 .
\]
We consider
\begin{equation}\label{eq:main}
 \prod_i(X-x_iY)+Y^d=1,\qquad X,Y\in K[T].
\end{equation}
\begin{theorem}\label{thm:main}
The solutions of \eqref{eq:main} are precisely
$\zeta(1,0)$ and $\zeta(x_i,1)$ with $\zeta\in K$ and $\zeta^d=1$.
\end{theorem}

In characteristic zero, Ziegler \cite[Theorem~1]{Z} imposed an additional
separation between the two highest degrees. The argument for strict
degrees in \cite[Sections~2--4]{C} supplies the order-unit method, the
exponent identities and the differential product used below.
In positive characteristic the expected leading term of a determinant
may vanish. An earlier treatment \cite[Section~3]{Early} assumed
nondegeneracy on every orbit of triples. Here we allow any mixture of
degenerate and nondegenerate triples. The Galois action need only be
transitive on individual roots. We give the necessary arguments in full.

Sections~2--5 already give the classification for $p\ge6d-8$.
Sections~6--9 complete the case $p\nmid d$, and Section~10 gives
a second elimination for its two exceptional leading systems.
Sections~11--13 treat $p\mid d$. The example in Section~5 explains
why this case requires a separate descent.

\section{Conjugate degrees in the polynomial order}

Use degree at infinity in $K((T^{-1}))$, with $\deg 0=-\infty$.
The notation $O(T^b)$ means degree at most $b$. For $i\ne j$ write
$w_{ij}=\deg(x_i-x_j)=\max(h_i,h_j)$, and put $w_{ii}=0$. Set
\[
 S_i=\sum_jw_{ij}=i h_i+\sum_{j>i}h_j,\quad S=S_0=S_1,\qquad
 D=\sum_{i<j} w_{ij}=\sum_{j=1}^n jh_j .
\]
Let $\Delta_i=\prod_{j\ne i}(x_i-x_j)$. The identity
\[
 f(x_i+z/\Delta_i)=1+z\prod_{j\ne i}
       \left(1+\frac{z}{\Delta_i(x_i-x_j)}\right)
\]
reduces to $1+z$ modulo $T^{-1}$. The simple root lifts uniquely, giving
a root $\beta_i$ with $\deg(\beta_i-x_i)=-S_i$. For $i\ne j$ we have
$\deg(\beta_i-x_j)=\deg(\beta_i-\beta_j)=w_{ij}$. These are all the
roots and they are distinct.

If $f$ has a nonconstant proper monic factor over $\kk$, both the factor
and the monic quotient have coefficients in $K[T]$ by Gauss's lemma.
Choose a root $\beta_s$ outside the factor. Evaluating the factor at $x_s$
gives degree $\sum_i w_{is}>0$, summed over its root indices $i$.
Yet that value divides $f(x_s)=1$. Thus $f$ is irreducible.
Fix the above embedding of its splitting field $M$ in the Laurent field.
The group $\Gamma=\operatorname{Gal}(M/\kk)$ acts transitively on the roots.
The unique extension of $d/dT$ to $M$ agrees with formal differentiation
and commutes with $\Gamma$.

Let $e_i$ be the coordinate vectors and let $\LL$ be the weighted graph
Laplacian, $(\LL z)_i=\sum_jw_{ij}(z_i-z_j)$.
\begin{lemma}\label{lem:unit}
For a root $\beta$ every unit in $R=K[T,\beta]$ is of the form
$\lambda\prod_j(\beta-x_j)^{m_j}$, with $\lambda\in K^\times$ and
$m_j\in\ZZ$. The exponents are unique up to a common integral shift.
\end{lemma}
\begin{proof}
The factors $\beta-x_j$ are units since their product is $-1$.
Their vectors of conjugate degrees are the columns of $-\LL$.
The norm of a unit lies in $K^\times$, so its degree vector has sum zero.
Since all off-diagonal weights are positive, $\ker\LL=\mathbb R\one$
over the reals. Write the vector as $-\LL z$ with $z_n=0$.

Choose integral $m$ with $m_n=0$ minimizing
$(z-m)^{\mathsf t}\LL(z-m)$. The pinned form is positive definite.
After division by $\prod_j(\beta-x_j)^{m_j}$ the resulting unit has
vector $v=-\LL(z-m)$. Compare with the two shifts of $m$ by
$\pm\one_J$, subtracting a constant vector to restore the last
coordinate if needed. This gives, for each nonempty proper $J$,
\[
 \left|\sum_{i\in J}v_i\right|
 \le \tfrac12\sum_{i\in J,j\notin J}w_{ij}.
\]
We can choose a set $J$ of any prescribed size from $2$ to $d$ such that
$v_i<\sum_{j\in J}w_{ij}$ for each $i\in J$. Start with one negative
coordinate, or with two vertices if $v=0$. If no outside vertex could
be added, the sum of $v_i$ outside would be at least the full positive
cut weight, contradicting the bound for $J^c$. The old strict inequalities
persist on enlarging $J$.

Write the reduced unit as $g(\beta)$ for $g\in K[T][z]$ of $z$-degree
$t<d$. If $t>0$, take $|J|=t+1$ and interpolate to obtain
\[
 [z^t]g=\sum_{i\in J}\frac{g(\beta_i)}
                 {\prod_{j\in J\setminus\{i\}}(\beta_i-\beta_j)}.
\]
Each summand has negative degree, impossible for the nonzero polynomial
on the left. If $t=0$ the norm forces a scalar. Uniqueness follows from
$\ker\LL=\mathbb R\one$, and a common shift changes only the scalar.
\end{proof}

For a solution put $\eta_i=X-\beta_iY$. Homogenizing $f$ gives $\prod_i\eta_i=1$.
Multiplication by $X-\beta Y$ on the free $K[T]$-module $R$ has determinant
one, so its adjugate gives the inverse in $R$.

Suppose now $L=\deg Y>0$. The differences $\eta_i-\eta_j$ have positive
degree $L+w_{ij}$. At most one $\eta_i$ can have nonpositive degree,
and the zero sum of the degrees forces exactly one negative degree.
Call its index the mark $r$ and put $t_i=w_{ir}$. Then
\[
 \deg\eta_i=L+t_i\quad(i\ne r),\qquad \deg\eta_r=-nL-S_r .
\]
By Lemma~\ref{lem:unit} and the columns of conjugate degrees,
\begin{equation}\label{eq:units}
 \eta_i=\lambda\prod_j(\beta_i-x_j)^{m_j},\qquad
 \LL(m-e_r)=L(d e_r-\one).
\end{equation}
For $1\le i\le n$ put $C_i=S_i+h_i$ and $v_i=\sum_{j<i} e_j-i e_i$.
In $\LL v_i$ the entries with index less than $i$ equal $C_i$, the entry
at $i$ equals $-iC_i$ and the rest vanish. Therefore
\begin{equation}\label{eq:mode}
 C_i v_i^{\mathsf t}(m-e_r)=dL v_i(r),\qquad
 C_i=(i+1)h_i+\sum_{j>i}h_j .
\end{equation}
These degree identities are over the integers. In particular
$C_i-C_{i-1}=i(h_i-h_{i-1})>0$ for $i\ge2$.

\section{Using only the nondegenerate triples}

For any solution with $Y\ne0$ the points $u_i=1/\eta_i$ are distinct.
A triple $I=\{i,j,k\}$ is \emph{degenerate} when
\[
 \left(\frac{u_i-u_j}{u_i-u_k}\right)'=0 .
\]
The kernel of differentiation on $M$ is $M^p$. Indeed, perfection of
$K$ gives $[M^p:K(T^p)]=[M:\kk]$ and hence $[M:M^p]=p$.
The kernel contains $M^p$ and excludes $T$. This reasoning also applies
in each intermediate field. Thus degeneracy means collinearity in the
affine space underlying the $M^p$-vector space $M$. In particular the
condition is symmetric. The collection $\UU$ of nondegenerate unordered
triples is $\Gamma$-invariant.

\begin{lemma}\label{lem:bound}
Assume $L>0$ and $\UU\ne\varnothing$. For an ordered listing of $I$ put
$A_i=(\beta_j-\beta_k)\eta_i$, with $A_j,A_k$ defined cyclically,
and $H_I=\max_{\ell\in I}\deg A_\ell$. Under uniform sampling from $\UU$,
\begin{equation}\label{eq:bound}
 L+1\le\frac{6D}{d}-\EE_{\UU}(H_I-L).
\end{equation}
In particular,
\begin{equation}\label{eq:rough}
 L+1\le\frac{3D+(3d-6)S_r}{d}\le (6-9/d)S_r .
\end{equation}
\end{lemma}
\begin{proof}
We have $A_i+A_j+A_k=0$ and
\[
 \frac{u_i-u_j}{u_i-u_k}
 =\frac{(\beta_i-\beta_j)\eta_k}{(\beta_i-\beta_k)\eta_j}
 =-\frac{A_k}{A_j},\qquad
 \left(-\frac{A_k}{A_j}\right)'=\frac{A_i'A_j-A_iA_j'}{A_j^2}.
\]
The Wronskian $W_I=A_i'A_j-A_i A_j'$ changes at most by sign under
permutations of the indices. It is nonzero exactly on $\UU$. Define
\[
 V_I=\prod_{\substack{a<b\\\{a,b\}\cap I\ne\varnothing}}(\beta_a-\beta_b),
 \qquad U_I=\frac{V_IW_I}{\eta_i\eta_j\eta_k}.
\]
In the expansion of $W_I$ each term contains at most one root derivative.
For $\ell\in I$ its possible denominator in
\[
 \beta_\ell'=-\frac{f_T(\beta_\ell)}
                   {\prod_{b\ne\ell}(\beta_\ell-\beta_b)}
\]
divides $V_I$ up to sign. The factors $\eta_\ell^{-1}$ are integral.
Consequently $\prod_{I\in\UU}U_I^2$ is integral, nonzero and fixed by $\Gamma$.
It lies in $\kk$ and hence in the integrally closed ring $K[T]$.

Let $w(I)=\sum_{\{a,b\}\subset I}w_{ab}$. Then
\[
 \deg V_I=\sum_{\ell\in I}S_\ell-w(I),\qquad
 \sum_{\ell\in I}\deg A_\ell=w(I)+\sum_{\ell\in I}\deg\eta_\ell .
\]
Write $W_I$ using the two terms left after omitting one of maximal
degree. Since $\deg b'\le\deg b-1$ for nonzero Laurent series $b$,
\[
 \deg U_I\le\sum_{\ell\in I}S_\ell-H_I-1 .
\]
The product has nonnegative degree. Every point occurs with probability
$3/d$ by transitivity on points, so the mean of $\sum_{\ell\in I}S_\ell$
is $6D/d$. This gives \eqref{eq:bound}. Only the point marginals enter this
average. The chosen place at infinity need not be $\Gamma$-invariant.

For a triple containing $r$, the two unmarked terms have common degree
$L+t_i+t_j$ for the two other indices $i,j$. The marked term has smaller
degree. For a triple avoiding $r$, consider the term indexed by a largest
$t_i$. In either case $H_I-L\ge\max_{i\in I}t_i$. For three nonnegative
numbers their maximum is at least their sum minus the sum of the three
pairwise minima. Each pair occurs with probability at most $3/d$.
Also $w_{ij}\le\max(t_i,t_j)$, so
\[
 \sum_{i<j}\min(t_i,t_j)\le(d-1)S_r-D,\qquad
 \EE_{\UU}(H_I-L)\ge\frac3d\bigl(D-(d-2)S_r\bigr).
\]
Use \eqref{eq:bound} and $D\le(d-1)S\le(d-1)S_r$ to obtain
\eqref{eq:rough}.
\end{proof}

\section{The possible marks}

Throughout this section suppose $L>0$ and $\UU\ne\varnothing$.

\begin{lemma}\label{lem:high}
If $r\ge2$, normalize $m_0=0$ and write $c=m-e_r$. Then $c_j=0$ for $j<r$
and $a=c_r=dL/C_r$ is a positive integer less than $6d-9$ divisible by $p$.
\end{lemma}
\begin{proof}
The entries up to $r$ follow successively from \eqref{eq:mode}. The
upper bound follows from \eqref{eq:rough} and $C_r>S_r$. Put
\[
 Z=X-x_rY,\qquad F_i=\frac{\eta_i}{\beta_i-x_r}=-Y+\frac{Z}{\beta_i-x_r}.
\]
The two summands of $Z=\eta_r+(\beta_r-x_r)Y$ have unequal degrees,
so $Z\ne0$ and $\deg Z=L-S_r$. For $i<r$ we have $\deg F_i=L$.
Subtracting $F_0$ from $F_i$ gives, for $1\le i<r$,
\[
 \deg(F_i/F_0-1)=h_i-S_r-2h_r,\qquad
 \frac{F_i}{F_0}=
 \prod_{j\ge r}\left(1+\frac{\beta_i-\beta_0}{\beta_0-x_j}\right)^{c_j}.
\]
If $p\nmid a$, the unique highest correction on the right for $i=1$
comes from the linear term at $r$. Its degree is $h_1-h_r$ and its
coefficient is $-a\,\lc(x_1)/\lc(x_r)\ne0$. This contradicts the degree
just computed. The expansion is valid also for integral negative
exponents, since each fraction added to one has negative degree.
\end{proof}

\begin{lemma}\label{lem:low}
If $L>0$ and $\UU\ne\varnothing$, neither $r=0$ nor $r=1$ is
possible in any positive characteristic.
\end{lemma}
\begin{proof}
For $r=1$ replace $X$ by $X-x_1Y$ and the centres by
$0,-x_1,x_2-x_1,\ldots,x_n-x_1$. The roots translate by $-x_1$ and
exchange their first two labels. The strict degrees persist and the
$\eta_i$ are only permuted. Thus $L$ is unchanged, $\UU$ remains
nonempty and we may take $r=0$.

Normalize $m_1=0$ and set $e=m_0-1$, $b_j=m_j$ for $j\ge1$. By
\eqref{eq:mode},
\[
 E_i=\frac{dL}{C_i}=e+\sum_{j=1}^{i-1}b_j-i b_i,\qquad
 E_{i-1}-E_i=i(b_i-b_{i-1})>0\quad(i\ge2).
\]
In particular $e=E_1>0$ and $b_i\ge i-1$. The identity for $E_1$ and
the row of \eqref{eq:units} indexed by $1$ give
\[
 L=\frac ed\left(2h_1+\sum_{j=2}^n h_j\right)
   =e h_1+\sum_{j=2}^n b_jh_j .
\]
Let $t=b_n$. Then $E_n=L/h_n>t$. Since $b_j\le t-(n-j)$ for $j<n$,
\[
 e>dt-\sum_{j=2}^{n-1}b_j
 \ge3t+\frac{(d-3)(d-2)}2\ge\frac{d^2+d-6}2.
\]
By integrality $e\ge A=(d^2+d-4)/2$. Weighting the two expressions
for $L$ by $3/14$ and $11/14$, respectively, gives $L\ge\sum_{j=1}^n\ell_j h_j$,
where
\[
 \ell_1=\frac{(11d+6)A}{14d},\qquad
 \ell_j=\frac{3A}{14d}+\frac{11(j-1)}{14}\quad(j\ge2).
\]
For $d\ge8$, we have $\ell_1>6/d$ and, with $v=d-8$,
\[
 28d(\ell_j-6j/d)=3v^2+73v+44+(22v+8)(j-2)>0\quad(j\ge2).
\]
Thus $L>6D/d$, contradicting \eqref{eq:bound}.

Let $d=7$. The action of $\Gamma$ is semilinear over $M^p$, so it takes
affine lines to affine lines. Any line containing $b\ge3$ of the points
$u_i$ has a distinct conjugate. Otherwise point transitivity would put
all seven points on it. Two different lines share at most one point,
hence $2b-1\le7$. For each pair at most two of the five remaining
points can give degeneracy. Counting by pairs, with each triple counted
three times, gives $|\UU|\ge(3/5)\binom73=21$.

On $I=\{i,j,k\}$ with $i<j<k$, the value $H_I-L$ is $h_j+h_k$.
This follows by comparing the three terms, also when $i=0$.
The mean sum of the three heights on $\UU$ is $3S/7$. The minimum is
nonnegative, and $\binom{6-i}{2}$ triples in the entire set have least
index $i$. Thus its conditional mean is at most
$\sum_{i=1}^6\binom{6-i}{2}h_i/21$. It follows from \eqref{eq:bound} that
\[
 L+1\le\sum_{j=1}^6 v_j^*h_j,\qquad
 v_j^*=\frac{6j-3}{7}+\frac1{21}\binom{6-j}{2}.
\]
But $\ell_1=1079/49>19/21=v_1^*$ and
$294(\ell_j-v_j^*)=3+7(j-2)(6-j)>0$ for $2\le j\le6$.
This is the final contradiction.
\end{proof}

\section{Complete degeneracy and descent}

\begin{proposition}\label{prop:descent}
Under the strict degree hypotheses with $d\ge7$ and $p\nmid d$, let
$(X,Y)$ solve \eqref{eq:main} with $Y\ne0$. If every triple is degenerate,
then $x_i'=0$ for every $i$ and $X'=Y'=0$.
\end{proposition}
\begin{proof}
Logarithmic derivatives of differences $u_i-u_j$ agree for pairs with
a common endpoint. Any two pairs can be connected through such pairs.
Hence $u_i'=\alpha u_i+\gamma$ with common $\alpha,\gamma\in M$.
Two distinct points determine them uniquely, so both are fixed by $\Gamma$.
Differentiating $u_i=(X-\beta_iY)^{-1}$ gives $\beta_i'=Q(\beta_i)$ with
\[
 Q(z)=\frac{X'-zY'+\alpha(X-zY)+\gamma(X-zY)^2}{Y}
     =A+Bz+Cz^2\in\kk[z].
\]

The polynomial $f_T+Q f_z$ vanishes at all the distinct roots of $f$.
Comparison at $z^{d+1}$ and $z^d$ yields
\[
 f_T+Q f_z=H f,\qquad H(z)=dB+C\left(dz+\sum_jx_j\right).
\]
Since $f(x_i)=1$, $f_T(x_i)=-x_i'\Delta_i$ and $f_z(x_i)=\Delta_i$,
\begin{equation}\label{eq:centres}
 (Q(x_i)-x_i')\Delta_i=H(x_i).
\end{equation}
For $i=1,n$ the two slopes
\[
 \frac{\beta_i'-\beta_0'}{\beta_i-\beta_0}=B+C(\beta_i+\beta_0)
\]
have degree at most $-1$. Subtract and divide by $\beta_n-\beta_1$
to obtain $\deg C\le-h_n-1$, then $\deg B\le-1$. Thus $\deg H(x_i)\le-1$
and \eqref{eq:centres} gives
$\deg(Q(x_i)-x_i')\le-S_i-1$. In particular $\deg A\le-S-1$.

Choose $Q_*(z)=B_*z+C_*z^2$ with $Q_*(x_i)=x_i'$ for $i=1,2$.
A common denominator is $x_1x_2(x_2-x_1)$. Put $V=Q-Q_*$.
The values $(V(x_i)-A)/x_i$ for $i=1,2$ have degrees at most
$-S-1-h_i$. Their difference is $(C-C_*)(x_2-x_1)$ up to sign, so
\[
 \deg(C-C_*)\le-S-1-h_1-h_2,\qquad
 \deg(B-B_*)\le-S-1-h_1.
\]
For $2\le i<n$ this bounds $\deg(Q_*(x_i)-x_i')$ by
$2h_i-S-1-h_1-h_2$. Multiplication by the common denominator gives
a polynomial of degree at most $2h_i-S+h_2-1<0$, since
$S\ge h_2+h_{n-1}+h_n>h_2+2h_{n-1}$. We have proved
$Q_*(x_i)=x_i'$ for every $i<n$, including $0$ and $1$ by construction.
The last centre is not needed in this step.

Suppose $H\ne0$ and put $m=\max(\deg H(0),\deg H(x_1))$.
This number is finite because $H$ has degree at most one in $z$.
Linear interpolation gives $\deg H(x_i)\le m+h_i-h_1$ for $i\ge1$.
For $i=3,4,5$ we have $i<n$ and
\[
 S_i-S=\sum_{j=1}^{i-1}(h_i-h_j)>h_i-h_1.
\]
Hence $\deg V(x_i)=\deg(H(x_i)/\Delta_i)<m-S$ at these three centres.
Interpolate $V$ there and evaluate at $x_a$ for $a=0,1$.
Each factor $(x_a-x_k)/(x_i-x_k)$ of a Lagrange multiplier has degree
$h_k-\max(h_i,h_k)\le0$ for distinct $i,k\in\{3,4,5\}$.
Both values $V(0),V(x_1)$ therefore have degree strictly below $m-S$.
Their maximum degree is exactly $m-S$ by \eqref{eq:centres} and
$S_0=S_1=S$, a contradiction.

Thus $H=0$. Since $p\nmid d$, first $C=0$, then $B=0$.
Equation~\eqref{eq:centres} at zero gives $A=0$ and at all centres
gives $x_i'=0$. Finally $Q(X/Y)=(X/Y)'=0$. Equation~\eqref{eq:main}
gives coprimality, so for $X\ne0$ we get $X\mid X'$ and $Y\mid Y'$.
The degree drop forces $X'=Y'=0$. If $X=0$ then $Y^d=1$ directly.
\end{proof}

\begin{remark}\label{rem:boundary}
The implication of Proposition~\ref{prop:descent} can fail for $p\mid d$.
Take $x_i=T^{1+(i-1)p}$ for $1\le i\le n$ and $x_0=0$.
Then $x_i'=x_i/T$, so $f_T+(z/T)f_z=(d/T)P=0$.
By separability $\beta_i'=\beta_i/T$. For the solution $(X,Y)=(0,1)$
we obtain $u_i'=-u_i/T$, so every triple degenerates although $x_1'=1$.
This example concerns the descent assertion for $Y\ne0$.
The solution itself belongs to the displayed list in Theorem~\ref{thm:main}.
\end{remark}

\paragraph{Reduction to high marks and the large-characteristic case.}
The listed pairs solve the equation. For $Y=0$ we must have $X^d=1$.
If $Y$ is a nonzero constant, a nonzero constant product in
\eqref{eq:main} would force all factors to be constant, contradicting
the positive degree of $x_1Y$. Thus one factor vanishes and $Y^d=1$.

Assume $p\nmid d$. If a solution with $L>0$ exists, fix $K,d$
and choose one with
minimal positive $L$ among all strict chains. If $\UU$ is empty,
Proposition~\ref{prop:descent} gives zero derivatives of the centres
and both components. Since $K$ is perfect these are $p$-th powers
in $K[T]$. Taking their $p$-th roots preserves \eqref{eq:main} by
injectivity of Frobenius and keeps the chain strict. The new degree
$L/p$ contradicts minimality. If $\UU$ is nonempty, Lemma~\ref{lem:low}
forces $r\ge2$. For $p\ge6d-8$ this already contradicts
Lemma~\ref{lem:high}, since $0<a<6d-9<p$ and $p\mid a$.
We now treat all the remaining high marks.

\section{The first surviving corrections}

Assume $p\nmid d$, $L>0$, $\UU\ne\varnothing$ and $r\ge2$.
With $m_0=0$ and $c=m-e_r$, Lemma~\ref{lem:high} and
\eqref{eq:units} give
\begin{equation}\label{eq:unit}
 \eta_i=\lambda(\beta_i-x_r)\prod_j(\beta_i-x_j)^{c_j},\quad
 \LL c=L(d e_r-\one),\quad
 c_j=0\ (j<r),\quad c_r=a=\frac{dL}{C_r}<6d-9.
\end{equation}
All degree comparisons and the triple bound \eqref{eq:bound}
precede the large-characteristic shortcut.

Set $b_r=0$ as an auxiliary value, keeping $c_r=a$. For $i>r$ let
$b_i=c_i$ and $q_i=b_i-b_{i-1}$. For $i\ge r$ write $E_i=dL/C_i$
and $z_i=h_i/L$. Taking the scalar product of \eqref{eq:unit} with
$\sum_{j<i}e_j-i e_i$, an eigenvector of $\LL$ of eigenvalue $C_i$,
gives
\[
 E_r=a,\qquad E_i=a+\sum_{r<j<i}b_j-i b_i=E_{i-1}-i q_i\quad(i>r).
\]
At the first step this reads $E_{r+1}=a-(r+1)b_{r+1}$ when
$r<n$, since $q_{r+1}=b_{r+1}$. Each $q_i$ is a positive integer
since the $C_i$ increase strictly.
Row zero yields $L=a h_r+\sum_{j>r} b_j h_j$. Consequently
$E_n=L/h_n>b_n=\sum_{i>r}q_i$, so
\begin{equation}\label{eq:cost}
 \sum_{i=r+1}^n(i+1)q_i<a\le6d-10 .
\end{equation}
The normalized heights follow exactly from
$C_i-C_{i-1}=i(h_i-h_{i-1})$,
\begin{equation}\label{eq:back}
 z_n=1/E_n,\qquad
 z_{i-1}=z_i-\frac{d q_i}{E_{i-1}E_i}\quad(i>r).
\end{equation}
These relations hold over the rationals. They are the high-mark
version of the backward recurrence in \cite[Section~4.2, (4.1)]{C}.

\begin{lemma}\label{lem:ties}
We have $d\ge2r$ and $p^{r-1}\mid a$. In particular $r+1\le n$,
and the jump $q_{r+1}$ satisfies $p^{r-2}\mid q_{r+1}$.
\end{lemma}
\begin{proof}
Set $Z=X-x_rY$. The unequal degrees of the two terms in
$Z=\eta_r+(\beta_r-x_r)Y$ give $\deg Z=L-S_r$, so $Z\ne0$. Put
\[
 F_i=\eta_i/(\beta_i-x_r)=-Y+Z/(\beta_i-x_r).
\]
If all $c_j$ were divisible by $p$, every $F_i$ would lie in $M^p$
by \eqref{eq:unit} and the perfection of $K$. Then
$u_i=1/Z+(Y/Z)F_i^{-1}$ would put all points on one affine line
over $M^p$, contradicting $\UU\ne\varnothing$.
In particular $r=n$ is already impossible, since in that case
the only possibly nonzero exponent of $c$ is $a$, divisible by $p$
by Lemma~\ref{lem:high}.

For $1\le i<r$ we have $\deg F_i=\deg F_0=L$. Subtracting gives
\begin{align}
 \deg(F_i/F_0-1)&=h_i-S_r-2h_r,\label{eq:exact}\\
 F_i/F_0&=\prod_{j\ge r}
 \left(1+\frac{\beta_i-\beta_0}{\beta_0-x_j}\right)^{c_j}.\label{eq:prod}
\end{align}
For $j\ge r$ put $\mu_j=p^{\nu_p(c_j)}$ with $\nu_p$ the ordinary
$p$-adic valuation of a positive integer. By Frobenius the first
correction in factor $j$ has degree $-\mu_j(h_j-h_i)$, since
$c_j/\mu_j$ is nonzero in $K$. At least one $\mu_j$ equals one. For that
index $h_j-h_i<S_r+2h_r-h_i$. Thus a unique smallest loss in
\eqref{eq:prod} would contradict \eqref{eq:exact}. Products of two
corrections have strictly larger loss than the minimum.

For $0<x<h_r$ put $\ell_j(x)=\mu_j(h_j-x)$, $j\ge r$.
At each $x=h_i$, $1\le i<r$, at least two lines attain the
minimum. If $k<j$ and $\mu_k\le\mu_j$, then $\ell_k<\ell_j$
throughout this interval. Thus every minimizing index after $r$
sets a new strict minimum in the list $\mu_r,\ldots,\mu_n$.

Let $A_i$ be the set of $\mu_j$ for minimizers at $h_i$.
These values are distinct for distinct minimizing lines.
If $j,k$ minimize at $x,y$ respectively with $x<y$, adding
$\ell_j(x)\le\ell_k(x)$ and $\ell_k(y)\le\ell_j(y)$ gives
$(\mu_k-\mu_j)(y-x)\ge0$. Hence
\[
  \min A_i<\max A_i\quad(1\le i<r),\qquad
  \max A_i\le\min A_{i+1}\quad(1\le i<r-1).
\]
Thus each further tie contributes at least one larger value.
In total we need at least $r$ distinct values.
There are $d-r$ indices, and the successive strict minima starting
with $\mu_r$ are decreasing powers of $p$. Thus $d\ge2r$ and
$\mu_r\ge p^{r-1}$. If $\mu_{r+1}<\mu_r$, at least $r-1$ such
minima remain starting with $\mu_{r+1}$, so $\mu_{r+1}\ge p^{r-2}$.
The same bound holds if $\mu_{r+1}\ge\mu_r$.
Since $c_{r+1}=q_{r+1}$, this proves the lemma.
\end{proof}

\section{Marks at least three}

By \eqref{eq:cost} and Lemma~\ref{lem:ties},
\begin{equation}\label{eq:basic}
 \frac{d(d+1)-(r+1)(r+2)}2+1+(r+2)(p^{r-2}-1)\le6d-10 .
\end{equation}
For $r\ge4$ the left side minus the right side increases with $d\ge2r$.
At $d=2r$ and $p=2$ this difference is
\[
 (3r^2-25r+20)/2+(r+2)(2^{r-2}-1),
\]
which equals $2$ at $r=4$ and increases thereafter. This excludes $r\ge4$.

For $r=3$ the lower bound for $a$ is $d(d+1)/2-9+5(p-1)$.
It exceeds $6d-10$ for $d\ge10$. For $d=7,8,9$ use $p\nmid d$ and
$p^2\mid a$. A prime at least 5 costs too much, and for $p=3$ the
possible intervals $[29,32]$ and $[37,38]$ contain no multiple of 9.
Thus $p=2$, with $a=24,28,32$ for $d=7$ or $a=44$ for $d=9$.
With $q_4=2$ and all later jumps one, the largest unused amounts
in \eqref{eq:cost} are $8$ and $3$ for $d=7$ and $9$, respectively.
Increasing the even integer $q_4$ by two costs $10$, so $q_4=2$.
The only possible successive minima of the $\mu_j$ are
$\mu_3,2,1$. The two distinct ties require all three. If $k$ is
the first index with $c_k$ odd, the lines of slopes $-2$ and $-1$
tie at $h_1$, whence $0<2z_4-z_k=z_1<z_3$.
The following table lists every allowed jump sequence from
\eqref{eq:cost}, with values computed by \eqref{eq:back}.
\[
\begin{array}{ccccc}
\toprule
 d&a&(q_4,\ldots,q_n)&z_3&2z_4-z_k\\
\midrule
 7&24&(2,1,1)&-37/10560&-3/440\\
 7&28&(2,1,1)&59/5400&17/1350\\
 7&32&(2,1,1)&1423/94848&53/2964\\
 7&32&(2,1,2)&205/51072&11/1596\\
 7&32&(2,2,1)&1/384&-1/12\\
 9&44&(2,1,1,1,1)&-71/68200&7/3100\\
\bottomrule
\end{array}
\]
Every row violates the required inequalities.

\section{Mark two}

For $r=2$, \eqref{eq:cost} gives
$d(d+1)/2-5\le a\le6d-10$, so $7\le d\le10$. Now $H_I-L$ is the
sum of the two largest $t_i$ on $I$. If $2\in I$, the two unmarked
terms give this sum. Otherwise write $I=\{i,j,k\}$ with $i<j<k$.
Then $k>2$, so $t_k=h_k$ and the term indexed by $j$ attains the
maximum $L+t_j+t_k$ because the $i$ term is at most this large
as $t_i\le t_j$, and $w_{ij}\le t_j$ bounds the $k$ term. Thus
$H_I-L\ge(2/3)\sum_{i\in I}t_i$. By \eqref{eq:bound} and the point
marginals, $6D-2S_2>dL$. Replacing $h_1$ by $h_2$ increases $D$
and leaves $S_2$ unchanged. The necessary tests are
\[
 z_2>0,\qquad R=14z_2+\sum_{j=3}^n(6j-2)z_j-d>0 .
\]

For fixed jumps set $E_j=a-\sum_{k=3}^j kq_k$. Since
$q_j/(E_{j-1}E_j)=(1/E_j-1/E_{j-1})/j$, telescoping \eqref{eq:back}
gives
\[
 \frac{z_i}{d}=\frac1{(i+1)E_i}-
 \sum_{j=i+1}^n\frac1{j(j+1)E_j}\quad(i\ge2).
\]
Thus $A(a)$ and $B(a)$ below must both be positive.
\begin{align*}
 A(a)&=\frac{a z_2}{d}=\frac13-\sum_{j=3}^n\frac{a}{j(j+1)E_j},\\
 B(a)&=\frac Rd=\frac{14}{3a}-1+
 \sum_{j=3}^n\left(3-\frac2{j(j+1)}\right)\frac1{E_j}.
\end{align*}
For the second identity the sum of the weights preceding index $j\ge3$
is $14+\sum_{i=3}^{j-1}(6i-2)=3j^2-5j+2$.
All $E_j$ are positive on the allowed interval. Each $a/E_j$ for $j\ge3$
decreases with $a$, so $A$ increases and $B$ decreases.

Start with $q_i=1$ for $3\le i\le n$. The column $J$ in the table
records the multiset of indices of extra unit increments. Each index
$i$ costs $i+1$. Thus $a_{\min}=d(d+1)/2-5+\sum_{i\in J}(i+1)$,
and $a_{\max}=6d-10$. The extra budgets for $d=7,8,9,10$ are
$9,7,4,0$, respectively. Only $d=7$ allows two extra increments,
of costs $4+4$ or $4+5$. Including the empty multiset gives
$7,5,2,1$ rows, respectively. Summing $a_{\max}-a_{\min}+1$ over
these rows gives $31+18+6+1=56$ integer cases. A negative $A(b)$
rules out $a\le b$, and a negative $B(c)$ rules out $a\ge c$.
The cutoffs need only cover the excluded integers. A dash omits
an unnecessary test.
{\small
\[
\begin{array}{ccrrrrr}
\toprule
 d&J&a_{\min}&b&A(b)&c&B(c)\\
\midrule
 7&\varnothing&23&23&-67/4928&27&-9187/226800\\
 7&3&27&29&-167/48944&30&-4369/75600\\
 7&4&28&29&-151/11466&30&-1789/215460\\
 7&5&29&30&-1361/395577&31&-509/10416\\
 7&6&30&-&-&31&-71045/1385328\\
 7&3,3&31&32&-117/3059&-&-\\
 7&3,4&32&32&-281/5733&-&-\\
\midrule
 8&\varnothing&31&33&-19/87360&34&-1903/113832\\
 8&3&35&38&-8437/875840&-&-\\
 8&4&36&38&-2833/166320&-&-\\
 8&5&37&38&-1493/62496&-&-\\
 8&6&38&38&-11341/394940&-&-\\
\midrule
 9&\varnothing&40&43&-1237/223200&44&-34133071/296761608\\
 9&3&44&44&-3070283/62047008&-&-\\
 10&\varnothing&50&50&-846615/20889056&-&-\\
\bottomrule
\end{array}
\]}

Only $d=7$ remains, with $a=24,25,26$ for $J=\varnothing$ and $a=30$
for $J=\{6\}$. These two tests use only rational heights and
apply to every allowed prime. In each case $c_3=1$, so $\mu_3=1$
and line 3 is strictly below every later line on $(0,h_2)$.
Only lines 2 and 3 can tie for the minimum. Their crossing is
positive precisely when $p^{\nu_p(a)}>h_3/h_2$. Indeed, equality
of the two losses forces
$h_1=(\mu_2 h_2-h_3)/(\mu_2-1)$ with $\mu_2=p^{\nu_p(a)}>1$.
Using \eqref{eq:back} and $p\mid a$ we obtain
\[
\begin{array}{c|cccc}
 a&24&25&26&30\\ \hline
 h_3/h_2&19/2&16525/5059&1833/769&165/4\\
 \text{possible }p&\text{none}&5&13&\text{none}
\end{array}
\]
Both remaining rows have $c=(0,0,a,1,2,3,4)$. In the same order their
$(z_2,z_3,z_4)$ are
\[
 \frac{(5059,16525,32450)}{900900},\qquad
 \frac{(769,1833,3289)}{90896}.
\]
In particular
\begin{equation}\label{eq:gaps}
 h_3>2h_2,\qquad h_4>h_3+h_2 .
\end{equation}

\section{The two exceptional leading systems}

Fix $(p,a)=(5,25)$ or $(13,26)$. We use ordinary logarithmic
derivatives $b'/b$ of nonzero functions. All series estimates use
$O(T^e)$ to mean degree at most $e$. For $i\ne2$, eliminate the factor
at the nearest centre using $\prod_j(\beta_i-x_j)=-1$. We have
\[
 F_i=\lambda(-1)^{c_i}\prod_{j\ne i}(\beta_i-x_j)^{c_j-c_i},
 \qquad \frac{F_i}{-Y}=1+O(T^{-S_2-t_i}).
\]
The second equality follows from $F_i=-Y+Z/(\beta_i-x_2)$ and
$\deg Z=L-S_2$. For $j\ne i$,
\[
 \frac{\beta_i-x_j}{x_i-x_j}=1+O(T^{-S_i-w_{ij}}).
\]
The logarithmic derivative of $1+O(T^{-k})$ for $k>0$ has degree at
most $-k-1$. As $S_i\ge S$, it follows that
\begin{equation}\label{eq:log}
 \Lambda_i:=\sum_{j\ne i}(c_j-c_i)\frac{x_i'-x_j'}{x_i-x_j}
   =\frac{Y'}{Y}+O(T^{-S-1})\qquad(i\ne2).
\end{equation}

Put $g_i=x_i'/x_i$ for $1\le i\le6$. Each nonzero $g_i$ has degree
between $-h_i$ and $-1$. If some $g_i$ is nonzero, define
\[
 N=\max(\deg g_1,\deg g_3,\deg g_4,\deg g_5,\deg g_6,\deg g_2+h_2-h_3).
\]
Then $N\ge-h_6$, even if only $g_2$ is nonzero, since in that
case $N\ge-h_3$. Let $v_i=[T^N]g_i$ for $i=1,3,4,5,6$.
Since $c_2$ vanishes in $K$,
\begin{equation}\label{eq:low}
 \Lambda_1-\Lambda_0
   =\sum_{j=3}^6 c_j\frac{x_1}{x_j-x_1}(g_j-g_1).
\end{equation}
Multiply by $(x_3-x_1)/x_1$ and take the coefficient of $T^N$.
The error in \eqref{eq:log} after this multiplication has degree
at most $-S-1+h_3-h_1<-h_6$. The terms with $j>3$ have degree below
$N$, so $v_3=v_1$.

For $i>j>0$ the slope in \eqref{eq:log} equals
\[
 g_i+\frac{x_j}{x_i-x_j}(g_i-g_j).
\]
Interchange the indices if $j>i$ and use $g_i$ for $j=0$.
When comparing $\Lambda_i-\Lambda_0$ for $3\le i\le6$ at degree $N$,
the only correction that can contribute involves $g_2$ in row $3$.
Indeed, its degree in row $i$ is at most $\deg g_2+h_2-h_i$.
Write $\kappa=[T^N]x_2 g_2/(x_3-x_2)$.
The coefficient of $v_i$ in row $i$ is $\sum_{j<i}c_j-(i+1)c_i$,
and the coefficient of $v_j$ for $j\ne i$, $3\le j\le6$, is
$-c_{\min(i,j)}$. Consequently
\begin{equation}\label{eq:matrix}
 \begin{pmatrix}
 -4&-1&-1&-1\\
 -1&-9&-2&-2\\
 -1&-2&-15&-3\\
 -1&-2&-3&-22
 \end{pmatrix}
 \begin{pmatrix}v_3\\v_4\\v_5\\v_6\end{pmatrix}
 +\begin{pmatrix}\kappa\\0\\0\\0\end{pmatrix}=0 .
\end{equation}
For example, the $j=2$ term in row $3$ has multiplier
$c_2-c_3=-1$ in $K$, producing $+\kappa$. This accounts for the
sign of the correction even if $\deg g_2>N$.
The determinant is $10584$, with residues $4$ and $2$ modulo $5$ and
$13$, respectively. If $\kappa=0$, the four displayed coefficients
vanish, as does $v_1=v_3$. Also $\deg g_2+h_2-h_3<N$, since equality
would give a nonzero leading coefficient in $\kappa$. This contradicts
the definition of $N$.

Suppose $\kappa\ne0$. Then $N\le h_2-h_3-1<-h_1$ by \eqref{eq:gaps},
so $g_1=0$. Apply the same multiplier $(x_3-x_1)/x_1$ in \eqref{eq:low}
and bound all the remaining terms. This gives
\[
 \deg g_3\le\max(-S-1+h_3-h_1,\ N+h_3-h_4)<-h_3 .
\]
Indeed $S>2h_3$ and $N+h_3-h_4\le h_2-h_4-1<-h_3$.
Thus $g_3$ vanishes identically. Knowing only $v_3=0$
would leave lower terms that the next multiplier could raise to
degree $N$. We can now multiply \eqref{eq:low} by $(x_4-x_1)/x_1$.
The error has degree at most $-S-1+h_4-h_1<-h_6$. The terms with
$j>4$ have degree below $N$, so $2v_4=0$ and $v_4=0$.
With $v_3=v_4=0$ the last two rows of \eqref{eq:matrix} have determinant
$321$ in the last two columns, nonzero in both characteristics. They
give $v_5=v_6=0$, and the first row gives $\kappa=0$, a contradiction.
This second comparison matters in characteristic $5$, where the first
diagonal cofactor of the full matrix is $-2765=0$ in $K$.
For instance the matrix equation alone with $\kappa=1$
admits $(v_3,v_4,v_5,v_6)=(0,4,3,4)$ in characteristic $5$.
The additional low-row comparison excludes precisely this possibility
and its nonzero scalar multiples.

It follows that $x_i'=0$ for every $i$. Separability of $f$ then gives
$\beta_i'=0$, and \eqref{eq:unit} gives $\eta_i'=0$. This contradicts
$\UU\ne\varnothing$ and completes the exclusion of high marks.

\begin{proof}[Proof of Theorem~\ref{thm:main} for $p\nmid d$]
If $Y$ is constant the equation gives the stated list directly.
Otherwise choose a solution of least positive $\deg Y$ across all strict
chains for the given $K,d$. The mark argument just proved, together with
Lemma~\ref{lem:low}, forces complete degeneracy. Since $p\nmid d$,
Proposition~\ref{prop:descent} gives zero derivatives of all centres, $X$
and $Y$. Taking $p$-th roots preserves the equation and strictness and
reduces the positive degree of $Y$, a contradiction.
\end{proof}

\section{A second check on the two small characteristics}

We give a second elimination starting from the same identities
\eqref{eq:log} and \eqref{eq:low}. It uses only the two height gaps
in \eqref{eq:gaps} beyond strict ordering and does not require the
choice of $N$. Write $\mathcal O=K[[T^{-1}]]$, with reduction meaning
constant term, and let $M_4$ denote the numerical matrix in
\eqref{eq:matrix}.

Take the five equations for $\Lambda_i-\Lambda_0$ in the order
$i=1,3,4,5,6$. Multiply the first by $(x_3-x_1)/x_1$. Treat
$g_1,g_3,g_4,g_5,g_6$ as unknowns and leave $g_2$ on the right.
All coefficients of the unknowns belong to $\mathcal O$. The first
row reduces to $(-1,1,0,0,0)$ by \eqref{eq:low}. In a high row,
for $i>j>0$ the coefficients in the slope
$(x_i g_i-x_j g_j)/(x_i-x_j)$ reduce to $1,0$, respectively.
Subtracting $\Lambda_0$ gives the row of $M_4$ and a zero coefficient
at $g_1$ after reduction. Thus the determinant reduces to $-10584$,
a unit in both characteristics. Reduction has been applied only to
the coefficients. The equations for the unknowns still retain
their full Laurent series and error bounds.

Before moving $g_2$ to the right, its coefficient is zero
in the low row and $c_i x_2/(x_i-x_2)$ in a high row. Write
$B=h_2-h_3-1$. Each term involving $g_2$ has degree at most $B$,
and the errors have degree at most $-S-1+h_3-h_1<B$ since
$S>2h_3$.
The inverse matrix has entries in $\mathcal O$. Therefore
\[
                 \deg g_i\le B\qquad(i=1,3,4,5,6).
\]
Since $B<-h_1$, we have $g_1=0$.

With $g_1=0$, the first scaled low row gives
\[
 \deg g_3\le\max\{-S-1+h_3-h_1,\ B+h_3-h_4\}<-h_3,
\]
because $B+h_3-h_4=h_2-h_4-1$ and $h_4>h_3+h_2$.
Thus $g_3=0$ as well.

Use the unknowns $(g_4,g_5,g_6,w)$, with
$w=x_2g_2/(x_3-x_2)=x_2'/(x_3-x_2)$. Return to the original
low row \eqref{eq:low} and multiply it by $(x_4-x_1)/x_1$.
Follow this row with the unscaled rows
$\Lambda_i-\Lambda_0$ for $i=3,5,6$. In the low row the coefficient
of $g_j$ for $j\ge4$ is $c_j(x_4-x_1)/(x_j-x_1)$. In the high rows
the coefficient of $w$ is $c_i(x_3-x_2)/(x_i-x_2)$. It equals $1$
in row $3$ and has strictly negative degree in rows $5$ and $6$.
All entries belong to $\mathcal O$, and the reduction is
\[
 \begin{pmatrix}
    2&0&0&0\\
   -1&-1&-1&1\\
   -2&-15&-3&0\\
   -2&-3&-22&0
 \end{pmatrix}.
\]
Its determinant is $2\cdot321=642$, nonzero modulo both $5$ and
$13$. The four errors have degree at most
$-S-1+h_4-h_1<-h_6$ since $S$ includes both $h_4$ and $h_6$.
The inverse over $\mathcal O$ preserves this bound. A nonzero
$g_j$ has degree at least $-h_j$ and a nonzero $w$ at least $-h_3$.
Hence all four unknowns vanish, which also gives $g_2=0$.
As in the first proof this contradicts $\UU\ne\varnothing$.

\section{The first change of variables when the characteristic divides the degree}
\label{sec:scale}

Let $p\mid d$. Suppose there is a solution with $L>0$ and minimize
$L$ over all strict chains for the given $K,d$. By the translation
in Lemma~\ref{lem:low} we may suppose $r\ne1$. All $X-x_iY$ are nonzero.
Take the largest power $q$ of $p$ dividing $d$ for which
\[
 x_i=D_0 u_i^q,\qquad D_0,u_i\in K[T],\quad u_0=0,
\]
where $D_0$ is monic with all zero multiplicities less than $q$.
Equivalently, at every finite point the orders of the nonzero
$x_i$ must agree modulo $q$. The common least nonnegative residues
give the orders of $D_0$, and constants have $q$th roots in $K$.
Initially $q=1$ is allowed. Here $u_i$ denote the new centres.
Write $e=\deg D_0$, $k=d/q$, $g_i=(h_i-e)/q$ for $i>0$,
$q_0=p^{\nu_p(d)}$ and $F=\kk$. Thus $0\le g_1<\cdots<g_n$.
We will use two further tests for degeneracy. Each test uses its
own points in $M$ with the same derivative $d/dT$. The degrees
$L,D,S_i,C_i$ and $H_I$ always refer to the original equation.

\begin{lemma}\label{lem:scaled}
We have $q=p^{\nu_p(d)}$ and $D_0'\ne0$. The elements
\[
 u_i,\qquad \xi_i=(\beta_i/D_0)^{1/q},\qquad w_*=(X/(D_0Y))^{1/q}
\]
belong to $M$ and satisfy a common equation $z'=Bz+Cz^2$ with
$B,C\in F$ and $C\ne0$. Moreover
\begin{equation}\label{eq:heightnew}
 h_n+2e+q\le h_1+2h_2 .
\end{equation}
\end{lemma}
\begin{proof}
The identity
$f_*(Z)^q=D_0^{-d}f(D_0 Z^q)$ for
$f_*(Z)=\prod_j(Z-u_j)+D_0^{-k}$ shows that the $\xi_i$ are
its $d$ distinct roots. They are separable over $F$ and
purely inseparable over $M$, hence in $M$. With $m=\sum_jm_j$
and $\rho=D_0^m$ in \eqref{eq:units}, put
\[
 \eta_i=\rho J_i^q,\quad
 J_i=\lambda^{1/q}\prod_j(\xi_i-u_j)^{m_j}=U-V\xi_i,
 \qquad U^q=X/\rho,\quad V^q=D_0Y/\rho .
\]
Subtracting two of the linear expressions puts $V$, then $U$, in
$M$, so separability gives $U,V\in F$ and $w_*=U/V$.
The action on the $\xi_i,J_i$ has the original labels.

\paragraph{The differential bound after scaling.}
Use $1/J_i$ to define the nondegenerate set $\UU_*$ as in Section~3.
For $I=\{i,j,l\}$ put $A_i^*=(\xi_j-\xi_l)J_i$ cyclically and
$W_I^*=(A_i^*)'A_j^*-A_i^*(A_j^*)'$. Then $A_i=D_0\rho(A_i^*)^q$.
If $\UU_*\ne\varnothing$ we claim
\begin{equation}\label{eq:scale-bound}
 L+q\le 6D/d-\EE_{\UU_*}(H_I-L)+q\deg\operatorname{rad}(D_0).
\end{equation}
Here $\operatorname{rad}$ denotes the monic squarefree part.
In the proof of Lemma~\ref{lem:bound} replace $U_I$ by
\[
 \operatorname{rad}(D_0)^q
 \frac{V_I(D_0\rho)^2(W_I^*)^q}{\eta_i\eta_j\eta_l}.
\]
At a finite place over $T=\alpha$ normalize $v(T-\alpha)=1$.
Put $t=v(D_0)/q$, $u=v(\rho)/q$, $\chi=\mathbf1_{t>0}$ and
$R_i=\sum_{j\ne i}v(\beta_i-\beta_j)$. All $\beta_i-x_j$ and $\eta_i$
are units there. Hence $v(\xi_i-u_j)=-t$ and $v(J_i)=-u$.
In implicit differentiation of $f_*$ the denominator has valuation
$R_i/q-(d-1)t$. The numerator terms from the centres have valuation
at least $-(d-1)t$, and the constant contributes at least $-dt-\chi$.
Thus $v(\xi_i')\ge-t-\chi-R_i/q$. Also $v(U)\ge-u$, $v(V)\ge t-u$.
These two inequalities follow from $U^q=X/\rho$ and $V^q=D_0Y/\rho$.
At $t=0$ these rational functions are regular, and at $t>0$
differentiation lowers their valuations by at most one.
Throughout, this finite-place derivative estimate is applied
directly only to rational functions over $K$. For elements of $M$
such as $\xi_i$ we use the implicit derivative with its denominator.
Consequently $v(J_i')\ge-u-\chi-R_i/q$. Writing
$R_I^{\max}=\max_{i\in I}R_i$, we obtain
\[
 v(A_i^*)\ge-(t+u),\qquad
 v((A_i^*)')\ge-(t+u)-\chi-R_I^{\max}/q .
\]
Each determinant term contains exactly one derivative, so
$v(W_I^*)\ge-2(t+u)-\chi-R_I^{\max}/q$.
As $v(V_I)\ge\max_{i\in I}R_i$, the displayed quantity is integral.
At infinity omit a largest term. Its two companions recover the
factor $(D_0\rho)^2$ exactly, and the differential loss is now $q$.
The same Galois product and point marginals give \eqref{eq:scale-bound}.

\paragraph{Excluding nondegeneracy at this stage.}
The extra term is at most $q h_1\le d h_1$.
The proof of Lemma~\ref{lem:low} applies to $r=0$ with
$\ell_1>d+6/d$ for $d\ge8$ and $1079/49>7+19/21$ for $d=7$.
The seven-point count now uses $1/J_i$. Their labels are still
permuted transitively, and the degree comparison concerns $H_I$.
For $r\ge2$, the same estimate
as in \eqref{eq:rough} still yields $a=dL/C_r<6d-9$, since
\[
 3((d-1)S_r-D)+(6d-9)h_r-d q h_1
 \ge \tfrac12(d^2+3d-12)h_1>0 .
\]
The proof that $p\mid a$ uses only the original units.
If all $c_j$ in \eqref{eq:unit} were divisible by $p$, we could
use the same normalization $m_0=0$ in the definition of $J_i$.
Adding an integer $a_0$ to every $m_j$ and adjusting $\lambda$ in
\eqref{eq:units} multiplies $\rho$ by $D_0^{d a_0}$ and all of
$J_i,U,V$ by $D_0^{-k a_0}$. This preserves degeneracy.
Then $F_i^*=J_i/(\xi_i-u_r)$ would lie in $M^p$, and
\[
 1/J_i=(1+V/F_i^*)/(U-u_rV),\qquad
 (U-u_rV)^q=(X-x_rY)/\rho\ne0
\]
would give collinearity. Thus the original first-correction
calculation in Lemma~\ref{lem:ties} applies. In that calculation
the only use of $\UU\ne\varnothing$ was to get at least one
$c_j$ prime to $p$, as just proved here from $\UU_*\ne\varnothing$.
All the degrees, jumps and losses there are computed before scaling.
This recovers
\eqref{eq:cost} and \eqref{eq:basic} without a restriction on $p$.

Section~7 excludes $r\ge4$. For $r=3$ and $p\mid d$ the lower
bound excludes $d\ge10$ and gives $49>32$ for $d=7$ and $46>44$
for $d=9$. At $d=8$ only $p=2$, $a=32,36$ with jumps $(2,1,1,1)$
remain. By \eqref{eq:back} their pairs $(z_3,2z_4-z_5)$ are
\[
 (-79/11856,-5/1482),\qquad (1031/246330,209/27370).
\]
Both violate $0<2z_4-z_5<z_3$ from the two ties.

For $r=2$ the bound on $H_I-L$ in Section~8 gives
$dL<6D-2S_2+d q h_1$. Thus $A(a)>0$ and $B(a)+q_0 z_2>0$
are necessary, using $q\le q_0$ and $h_1<h_2$. The cost still gives
$7\le d\le10$. Using only the $A$ column of the full table in
Section~8 and $p\mid a,d$ leaves the following cases, all with
empty extra multiset.
\[
\begin{array}{c|rrrr}
(d,p,a)&(7,7,28)&(8,2,34)&(8,2,36)&(8,2,38)\\ \hline
 B(a)+q_0z_2 &-3/160&409/417384&-983/11484&-33143/214396
\end{array}
\]
For the positive entry $\mu_2=2<h_3/h_2=6137/1385$ and
$\mu_3=1$, precluding a tie. Hence $\UU_*=\varnothing$.

\paragraph{The differential equation.}
The proof of Proposition~\ref{prop:descent}, starting with $1/J_i$,
gives $\xi_i'=R(\xi_i)$ and $w_*'=R(w_*)$ for $R(Z)=A+BZ+CZ^2$
over $F$. Put $s_i=\sum_{j\ne i}\deg(u_i-u_j)$. Comparing the two
highest coefficients and evaluating at $u_i$ gives
\[
 (R(u_i)-u_i')\prod_{j\ne i}(u_i-u_j)
  = D_0^{-k} H_*,\qquad H_*=C\sum_j u_j+kD_0'/D_0 .
\]
Indeed $f_{*,T}+R f_{*,Z}=C(\sum u_j)f_*$ since $p\mid d$.
The slopes between $\xi_0$ and $\xi_1,\xi_n$ give
$\deg C\le-g_n-1$ and $\deg B\le-1$, so the centre errors
have degrees at most $-s_i-ke-1$.

For clarity, the interpolation in Proposition~\ref{prop:descent}
works also at $g_1=0$. Fit $R_*(Z)=B_*Z+C_*Z^2$ to $u_1',u_2'$
at $u_1,u_2$. The corresponding coefficient errors have degrees
at most $-s_0-ke-1-g_1$ and $-s_0-ke-1-g_1-g_2$.
For $2\le i<n$ multiplication of $R_*(u_i)-u_i'$ by
$u_1u_2(u_2-u_1)$ gives a polynomial of degree at most
$2g_i-s_0-ke+g_2-1<0$. Thus $R_*(u_i)=u_i'$ for all $i<n$.
If $H_*\ne0$, the values of $R-R_*$ at $u_3,u_4,u_5$ have
degrees strictly below $\deg H_*-ke-s_0$ since $s_i>s_0$ there.
Interpolation at zero gives the same strict bound there, a
contradiction. Hence $H_*=A=0$ and $R(u_i)=u_i'$ for every $i$.

If $p\mid k$, then $C=0$ since $\sum u_j\ne0$. The nonzero $u_i$
have equal logarithmic derivatives. Their zero multiplicities at
each finite point agree modulo $p$ by taking residues. Hence
$u_i=D_1 v_i^p$ with $D_1$ monic and all multiplicities below $p$.
Every zero multiplicity in $D_0D_1^q$ is at most
$(q-1)+q(p-1)=pq-1$. Since $pq\mid d$, this contradicts
maximality of $q$.
Thus $q=q_0$. If $D_0'=0$, all $x_i',\beta_i'$ vanish, and
\eqref{eq:units} gives $\eta_i'=0$. Subtraction gives $X'=Y'=0$.
Taking simultaneous $p$-th roots contradicts minimality of $L$.
Now $H_*=0$ forces $C\ne0$. Finally
\[
 C=\frac{u_2'/u_2-u_1'/u_1}{u_2-u_1}
\]
has degree at least $-g_1-2g_2$. Comparing with $-g_n-1$
proves \eqref{eq:heightnew}.
\end{proof}

\section{Fixing three centres and taking a maximal common root}
\label{sec:proj}

Choose any three distinct centre labels $a,b,c$ and put
\[
 \delta=x_b-x_a,\qquad
 \gamma(z)=\frac{z-x_b}{z-x_a},\qquad s=\gamma(x_c),\qquad
 \phi(z)=\gamma(z)/s,\qquad w=X/Y .
\]
Let $Q$ be the largest power of $p$ for which all finite images
under $\phi$ of the centres, roots and $w$ belong to $M^Q$.
This condition is independent of the ordered triple. Changing
the three points sent to $\infty,0,1$ uses a fractional linear map
over $M^Q$ whenever the condition holds. With $a,b,c=0,1,2$
respectively,
\[
 \phi(x_3)-1=\frac{x_1(x_3-x_2)}{x_3(x_2-x_1)}
 \quad\text{has degree } h_1-h_2<0 .
\]
Since $F\cap M^{p^j}=F^{p^j}$ by separability, every admissible
power divides $h_2-h_1$. Thus $Q$ is finite.
The logarithmic derivative of the difference of
two distinct solutions in Lemma~\ref{lem:scaled} is $B+C(z_i+z_j)$.
Thus their cross ratios have zero derivative and belong to $M^p$.
The original points arise by taking $q$th powers and multiplying
by $D_0$, whence $Q\ge pq$.

Write $P_0=Q/q$ and define
\[
 b_i^Q=\phi(\beta_i),\qquad y_j^Q=\phi(x_j)\ (j\ne a),\qquad W^Q=\phi(w).
\]
Here $b_i$ are new root coordinates. We have $y_j,W\in F$ by
separability. Also $\prod_i\gamma(\beta_i)=f(x_b)/f(x_a)=1$, so
$s^d\in F^Q$. Taking $q$th roots gives $s^k\in F^{P_0}$.
As $\gcd(k,P_0)=1$, a B\'ezout identity gives $s\in F^{P_0}$.
Put $c_0=s^{-1/P_0}$. Its derivative may be nonzero.

In fact $pq\le Q\le q^2$. To see the upper bound, use the
triple $(0,1,2)$. Then $s=(1-u_1/u_2)^q$, and
$(u_1/u_2)'=C(u_1-u_2)u_1/u_2\ne0$ by Lemma~\ref{lem:scaled}.
Thus $s\notin F^{pq}$, so $P_0\le q$. In particular, if $q=p$
then $Q=p^2$ and $c_0'\ne0$ in these coordinates.

For any of the triples, by Galois invariance
$G(Z)=\prod_i(Z-b_i)$ is in $F[Z]$. Comparing roots and leading
coefficients gives $G(Z)^Q=\mathcal F(Z^Q)$, where
\begin{align*}
 \mathcal F(U)&=(U-s^{-1})^d f\left(x_a+\frac{\delta}{1-sU}\right)\\
 &=(U-s^{-1})^d+
 (-1)^d s^{-d}\delta\prod_{j\ne a}\big((x_b-x_j)-(x_a-x_j)sU\big).
\end{align*}
The second summand has degree $d-1$ in $U$ and distinct zeros
$y_j^Q$ for $j\ne a$. The first is $(Z^q-c_0)^{kQ}$ at $U=Z^Q$.
Taking the difference in $F[Z]$ gives, for some $J\in F^\times$,
\begin{equation}\label{eq:newG}
 G(Z)=(Z^q-c_0)^k+J\prod_{j\ne a}(Z-y_j).
\end{equation}

For $I=\{i,j,l\}$ put $B_i=(b_j-b_l)(W-b_i)$ cyclically.
Use
\[
 \phi(z)-\phi(z')=\frac{\delta(z-z')}{s(z-x_a)(z'-x_a)}
\]
at two roots and at $w$ and a root. This gives
\[
 A_i=\kappa_I B_i^Q,\qquad
 \kappa_I=\frac{s^2(X-x_aY)}{\delta^2}\prod_{t\in I}(\beta_t-x_a).
\]
Let $\mathcal V$ consist of the triples with $(B_i/B_j)'\ne0$.
Equivalently these are the noncollinear triples of $1/(W-b_i)$
over $M^p$. This set is Galois invariant. Since $(B_i/B_j)^Q=A_i/A_j$,
uniqueness of the $Q$th root fixes the ordered ratio $B_i/B_j$
even before differentiation. Thus both the set and the following
expression are independent of the choice of the three centres.
\[
 \kappa_I^2\Omega_I^Q=A_j^2\big((B_i/B_j)'\big)^Q,\qquad
 \Omega_I=B_i'B_j-B_iB_j'.
\]

\begin{lemma}\label{lem:projective}
If $\mathcal V\ne\varnothing$, then
\[
                 dL<6D+d^2(h_1+2h_2).
\]
\end{lemma}
\begin{proof}
At a finite place use the valuation and $R_i$ from the proof of
Lemma~\ref{lem:scaled}. Write $\pi=T-\alpha$. Let $m$ be the minimum
of $v(x_i-x_j)$ over all distinct pairs of centres. Group all
centres by the residues of $x_i/\pi^m$. These quotients are
integral because $x_0=0$. There are at least two groups.

If there are at least three groups, take $a,b,c$ in different groups,
interchanging $a,b$ if needed to ensure
$v(X-x_aY)\le v(X-x_bY)$. Then $v(\delta)=m$ and $t=v(s)=0$.
If there are just two groups, choose $b,c$ with smallest difference
valuation among all pairs within a group and take $a$ in the other
group. Now $v(\delta)=m$ and $t=v(s)>0$ is the smallest excess of a
within-group valuation over $m$. Since $P_0\mid t$, we have $Q\le qt$
in this case. Put
\[
 \tau_\alpha=\begin{cases}dm&t=0,\\ qm+Q&t>0.\end{cases}
\]
In the two-group case at least two of $x_0,x_1,x_2$ lie in the same
group. In both cases
\[
 \tau_\alpha\le d(m+t)\le d\,v(x_1x_2(x_2-x_1)),\qquad
 \sum_\alpha\tau_\alpha\le d(h_1+2h_2).
\]

Put $Z_a=X-x_aY$. The difference formulas give
\[
 v\big(s(b_i-b_j)^Q\big)=m+v(\beta_i-\beta_j),\qquad
 v\big(s Z_a(W-b_i)^Q\big)=m .
\]
We claim
\begin{equation}\label{eq:localnew}
 v(s(b_i')^Q)\ge m-\tau_\alpha-R_i,\qquad
 v(s Z_a(W')^Q)\ge m-\tau_\alpha .
\end{equation}
For the first inequality $G_Z(b_i)^Q$ has valuation
$(d-1)(m-t)+R_i$. If $t=0$ all $b_i$ are integral, so the rational
coefficients of $G$ and their derivatives are regular. This gives
the assertion by implicit differentiation. If $t>0$ we estimate
$G_T(b_i)^Q$ by the two terms of \eqref{eq:newG}. For the first,
\[
 v((b_i^q-c_0)^Q)=q(m-t),\qquad v((c_0')^Q)\ge-qt-Q ,
\]
so the contribution has valuation at least $(d-q)m-dt-Q$.
For the second, the expansion of $\mathcal F$ shows that the
$Q$th power of its coefficient of $Z^j$ has valuation at least
$dm+(j-d)t$. Differentiate the rational coefficient before taking
its $Q$th power. This costs at most $Q$, and $v(b_i^Q)=-t$.
The contribution is thus bounded below by $dm-dt-Q$.
Thus the bound for $v(s(b_i')^Q)$ is at least
\[
 t+(d-q)m-dt-Q-(d-1)(m-t)-R_i=m-qm-Q-R_i .
\]
This proves the first inequality.
For the second, $W$ is regular if $t=0$ by our ordering. If $t>0$,
use $W^Q=(X-x_bY)/(s Z_a)$ and rational differentiation to obtain
the lower bound $v(X-x_bY)-Q\ge-Q$.

In each determinant term only one factor of one $B_i$ is differentiated.
Pair its two factors with $s$ and $sZ_a$, respectively, after
taking $Q$th powers. The undifferentiated factors give at least $m$
each. The differentiated factor gives at least
$m-\tau_\alpha-\max_{i\in I}R_i$ by \eqref{eq:localnew} and $v(Z_a)\ge0$.
As $v(\kappa_I)=2t+v(Z_a)-2m$, this yields
\[
 v(\kappa_I^2\Omega_I^Q)\ge-\tau_\alpha-\max_{i\in I}R_i .
\]
The product of the squares over $\mathcal V$ of
\[
 \left(\prod_\alpha(T-\alpha)^{\tau_\alpha}\right)
 \frac{V_I\kappa_I^2\Omega_I^Q}{\prod_{i\in I}\eta_i}
\]
therefore lies in $K[T]\setminus\{0\}$. The choice of coordinates
was local, but the quantities being multiplied are independent of
that choice up to sign. At infinity omit a largest $A_i$ as before.
The common factor cancels and the differential loss is $Q$. Thus
\[
 L+Q\le 6D/d-\EE_{\mathcal V}(H_I-L)+d(h_1+2h_2).
\]
Since $H_I\ge L$, this proves the lemma.
\end{proof}

\begin{lemma}\label{lem:no-proj}
Every triple at the maximal level is degenerate.
\end{lemma}
\begin{proof}
Suppose $\mathcal V\ne\varnothing$. Let $b=\max(2,r)$.
The integer equations \eqref{eq:mode} give
\[
 E_i=dL/C_i\in\ZZ_{>0}\quad(i\ge b),\qquad
 E_{i-1}-E_i=i q_i,\quad q_i\in\ZZ_{>0}\quad(i>b),
\]
as in Sections~4 and~6. For $r=0$ we use only the equations
starting at $i=2$. We first show $b<n$ and, for $r\ge3$,
\begin{equation}\label{eq:jumpnew}
                     q_{r+1}\ge p^{r-2}.
\end{equation}
For $r\ge3$ normalize $m_0=0$ and use $c_j=m_j-\mathbf1_{j=r}$.
The entries before $r$ vanish, $c_r=E_r$, and $c_j$ for $j>r$
are the partial sums of the jumps starting at $r+1$. These facts
and \eqref{eq:exact}--\eqref{eq:prod} only use the original units
and degrees. We allow all the $c_j$ to be divisible by $p$. The argument
with $F_i^*$ in Section~\ref{sec:scale} was specific to that
scaling. In the present coordinates the factor $(b_i^q-c_0)^k$
in \eqref{eq:newG} need not be a $p$th power.

Adjoin the exact loss itself to the family of lines. With
$\mu_j=p^{\nu_p(c_j)}$ for $j\ge r$, the minimum of
\[
        \mu_j(h_j-x)\quad(r\le j\le n),\qquad S_r+2h_r-x
\]
is attained at least twice at each $x=h_i$, $1\le i<r$.
If a genuine factor alone attained the minimum, its first correction
would survive too early. If the last line alone attained it, every
correction would come too late. The extra line has height
$S_r+2h_r>h_n$ and weight one. As in Lemma~\ref{lem:ties}, only
successive strict minima in the list of weights can contribute.
As $x$ increases, minimizing weights are nondecreasing. Thus $r-1$
ties require at least $r$ distinct weights among $d-r+1$ lines.
In particular $2r\le d+1$ and $r<n$. If $\mu_{r+1}<\mu_r$, at least
$r-1$ successive minima remain starting with $\mu_{r+1}$. Otherwise
$\mu_{r+1}\ge\mu_r$. Hence $q_{r+1}=c_{r+1}\ge\mu_{r+1}\ge p^{r-2}$.

In the bound of Lemma~\ref{lem:projective}, raise $h_1,\ldots,h_b$
to $h_b$ on the right. This leaves $C_b$ unchanged and gives
\[
 E_b<
 \frac{(6d-3)d h_b+\sum_{j>b}6j(h_j-h_b)}
      {d h_b+\sum_{j>b}(h_j-h_b)}
 \le 6d-3 .
\]
Thus $E_b\le6d-4$. Since $C_b\ge(d-1)h_b+h_n$ and
$h_n<3h_2\le3h_b$ by \eqref{eq:heightnew}, we have
$E_n/E_b=C_b/(d h_n)>(d+2)/(3d)$. It follows that
\[
 \frac{d(d-1)}2-3\le M_0:=\sum_{i>b}i q_i
   =E_b-E_n<\frac{2(d-1)}{3d}(6d-4)<4(d-1).
\]
The lower bound is immediate for $b=2$. For $b=r\ge3$ it improves
by one, by \eqref{eq:jumpnew} and
$(r+1)2^{r-2}\ge1+\sum_{i=3}^{r+1}i$. The latter holds at $r=3$
with equality and the left side increases by $(r+3)2^{r-2}>r+2$.

This excludes $d\ge9$. For $b\ge3$ we would have
$26\le M_0<77/3$ at $d=8$ and, since $p=7$ at $d=7$,
$28\le M_0<152/7$ there. Only $b=2$ and $d=7,8$ remain.
Telescoping \eqref{eq:back} from $n$ down to $2$ gives
\[
 \frac{h_2}{h_n}=d\frac{E_n}{E_2}
 \left(\frac13-\sum_{j=3}^n\frac{E_2}{j(j+1)E_j}\right).
\]
The parenthesis is positive. Replacing $E_2$ by $6d-4$ and every
$q_i$, $i\ge3$, by one increases or preserves every
$E_j/E_2=1-\sum_{i=3}^j i q_i/E_2$ and hence both positive factors.
The comparison values need not come from a solution.
The resulting bounds are
\[
 \begin{array}{ccc}
 d&\text{comparison values of } E_2,\ldots,E_n&\text{upper bound on } h_2/h_n\\ \hline
 7&38,35,31,26,20&4943/15314\\
 8&44,41,37,32,26,19&341505/1735448
 \end{array}
\]
Both are below $1/3$, contradicting \eqref{eq:heightnew}.
\end{proof}

\section{The contradiction at the maximal level}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main} for $p\mid d$]
Fix $(a,b,c)=(0,1,2)$ in Section~\ref{sec:proj}. Thus
$\delta=x_1$ and $s=1-x_1/x_2$.
By Lemma~\ref{lem:no-proj} the points $1/(W-b_i)$ have all triples
degenerate. The argument of Proposition~\ref{prop:descent} gives
\[
 b_i'=R_*(b_i),\qquad W'=R_*(W),\qquad
 R_*(Z)=A+BZ+CZ^2\in F[Z].
\]
Indeed, if $u_i^*=1/(W-b_i)$, complete degeneracy gives
$(u_i^*)'=\alpha u_i^*+\lambda$ with Galois invariant coefficients.
Thus $R_*(Z)=W'+\alpha(W-Z)+\lambda(W-Z)^2$.
Since $p\mid d$, the polynomial $G_T+R_*G_Z$ vanishes on the roots
and has degree at most $d$. Its leading coefficient gives
\[
                  G_T+R_*G_Z=HG,\qquad H=C\sum_i b_i .
\]
The degrees of $b_0,b_1,b_i$ for $i\ge2$ are $(S+h_1)/Q$,
$-(S+h_1)/Q$, and zero, respectively. Comparing the logarithmic
derivatives of $b_0-b_1$ and $b_2-b_1$ gives
\[
                 \deg C\le-(S+h_1)/Q-1,\qquad \deg H\le-1 .
\]

Define a polynomial of degree at most two and rational functions by
\begin{align*}
 \mathcal R(z)&=\frac{s z^2}{\delta}
 \left[A^Q+B^Q\frac{1-\delta/z}{s}
              +C^Q\left(\frac{1-\delta/z}{s}\right)^2\right],\\
 v_0&=0,\qquad v_i=\frac{s x_i^2}{\delta}(y_i')^Q\quad(i>0).
\end{align*}
Here $v_i$ are scalars, independent of the eigenvectors in Section~2.
We claim
\begin{equation}\label{eq:interproj}
 (\mathcal R(x_i)-v_i)\Delta_i=H^Q+K_0 x_i^q,\qquad
             K_0=k(c_0')^Q(-s/\delta)^q .
\end{equation}
For $i>0$ formula \eqref{eq:newG} gives
$G_T(y_i)=-k c_0'(y_i^q-c_0)^{k-1}-y_i'G_Z(y_i)$.
By coefficient comparison in $G(Z)^Q=\mathcal F(Z^Q)$ we have
$G_Z(Z)^Q=\mathcal F_U(Z^Q)$, since the integer coefficient $j$
in a formal derivative satisfies $j^Q=j$ in $K$. The logarithmic
derivative of $(U-s^{-1})^d$ in $U$ vanishes. Hence
\[
 \frac{G_Z(y_i)^Q}{G(y_i)^Q}=
 \frac{\mathcal F_U(y_i^Q)}{\mathcal F(y_i^Q)}
 =\frac{s x_i^2}{\delta}\Delta_i,\qquad
 (y_i^q-c_0)^Q=(-\delta/(s x_i))^q .
\]
Evaluation of the differential identity for $G$ gives
\eqref{eq:interproj}. At $i=0$, use
$\sum_i b_i^Q=(\delta/s)\Delta_0$, which follows from
$f_z(0)/f(0)=-\sum_i1/\beta_i$, and $\mathcal R(0)=C^Q\delta/s$.

Since $\deg(c_0-1)=(h_1-h_2)/P_0$, we have
$\deg K_0\le-q h_2-Q$. Also $v_0=v_1=v_2=0$, so
$\deg\mathcal R(x_i)\le-S-Q$ for $i=0,1,2$. Interpolation at these
three points and \eqref{eq:interproj} give, for $i\ge3$,
\begin{align*}
 \deg\mathcal R(x_i)&\le-S-Q+2h_i-h_1-h_2<-h_1-2h_2,\\
 \deg(\mathcal R(x_i)-v_i)&\le-S_i+q(h_i-h_2)-Q\\
 &\le h_i-dh_2-Q<-h_1-2h_2 .
\end{align*}
Here $S>2h_n+h_2$ follows from $n\ge6$ and $h_n<3h_2$.
We used $S_i\ge(d-1)h_i$ and $q\le d$ in the second bound.
But $y_i^Q=x_2(x_i-x_1)/(x_i(x_2-x_1))$, so the reduced denominator
of $y_i$ has degree at most $(h_i+h_2)/Q$. If $y_i'\ne0$, the
quotient rule gives $\deg v_i\ge-h_1-2h_2$. Thus all $v_i$ vanish.

Suppose $\mathcal R=\sum_{l=0}^2 R_l z^l$ is nonzero. Put
$M_0(x)=\max_l(\deg R_l+lx)$. For all $i=2,\ldots,n$ we have
\[
                       S_i+M_0(h_i)>\deg H^Q .
\]
This is immediate for $H=0$. Otherwise \eqref{eq:interproj} at zero
gives $\deg R_0+S=\deg H^Q$ and $S_i>S$. The maximum in $M_0$
can tie at no more than two heights. At every other index
\eqref{eq:interproj} forces $K_0\ne0$ and
\[
                    S_i+M_0(h_i)-q h_i=\deg K_0 .
\]
On the entire sequence $i=2,\ldots,n$ the successive secant
slopes of the left side increase strictly, since
$(S_{i+1}-S_i)/(h_{i+1}-h_i)=i$ and $M_0$ is convex.
Skipping any tied heights preserves strict increase, as the
remaining slopes are weighted averages over disjoint consecutive
intervals. Thus a given level occurs at most twice.
This accounts for at most four indices, whereas $n-1\ge5$.

We conclude that $\mathcal R=0$, so $A=B=C=0$.
All $b_i,W,y_j$ now have zero derivative. All the original finite
images therefore belong to $M^{pQ}$, contradicting maximality.
This excludes positive $L$ also when $p\mid d$. The constant cases
were settled in Section~5.
\end{proof}

\section*{AI-use disclosure}
This manuscript was primarily generated with the assistance of AI. Independent human verification is not claimed.

\end{document}